\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,xcolor}
\definecolor{ink}{HTML}{174D68}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdftitle={A Lean proof of the hardness exponent for independent set, clique and coloring},
 pdfauthor={Magnús M. Halldórsson}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\repo}{https://github.com/magnusmhalldorsson/ArrayPCP-Hardness}
\newcommand{\rev}{005682d26a255c38326781cb69cccd895456c5ed}
\newcommand{\src}[2]{\href{\repo/blob/\rev/#1}{\texttt{#2}}}
\newcommand{\modu}[1]{\src{ArrayHardness/#1.lean}{#1}}
\newcommand{\pointer}[1]{\par\smallskip\noindent{\small\color{ink}\textbf{Lean.} #1\par}}
\newcommand{\F}{\mathbb F_p}
\newcommand{\E}{\mathbb E}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ep}{\mathrm e_p}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{\vspace*{-2.8em}\bfseries A Lean proof of the hardness exponent\\for independent set, clique and coloring}
\author{Magn\'us M. Halld\'orsson}
\date{}
\begin{document}
\maketitle
\vspace{-2.1em}
\begin{abstract}
A quasipolynomial-time approximation within
\(n/2^{(\log_2 n)^{1/2+\gamma}}\) for any one of maximum independent set,
maximum clique and minimum coloring, for any fixed \(\gamma>0\), would give
a bounded-error randomized quasipolynomial-time algorithm for SAT.
This matches the power of the logarithm in the algorithmic guarantee.
We give a guide to a Lean proof of the implication for uniform randomized
algorithms reporting integer values. The proof includes the probabilistically
checkable proof construction, an inverse theorem for Gowers norms with a
dimension-dependent loss, and the running time of the composed SAT machine.
The key parameter is the dimension of an array whose accepted entries
can be specified by a small number of field elements.
\end{abstract}

\section{How much can one save over the trivial bound?}
One vertex gives an \(n\)-approximation for independent set. Giving each
vertex its own color does the same for coloring. Write the improvement over
this starting point as a \emph{gain} \(g\), so the approximation factor is
\(n/g\). We use base two logarithms.

Following Lovett~\cite{lovett}, Song~\cite[Theorem~4.6]{song} achieved
gain \(2^{\Omega(\sqrt{\log n})}\) in quasipolynomial time for independent
set. Complementation gives clique. The same power is available for coloring,
as we explain below. In the other direction, Khot and Ponnuswami~\cite{kp}
obtained hardness with power \(3/4+\varepsilon\) for clique and coloring.
We close the gap between these powers under a hardness assumption on SAT.

\begin{theorem}\label{thm:main}
Fix \(\gamma>0\) and any one of the three problems. Suppose a uniform
randomized quasipolynomial-time algorithm on every sufficiently large
\(n\)-vertex graph reports an integer value within a factor
\[
             R(n)=n/g(n),\qquad g(n)=2^{(\log n)^{1/2+\gamma}},
\]
as defined in Section~\ref{sec:model}, with probability at least \(2/3\)
on each input. Then SAT has a uniform randomized quasipolynomial-time
algorithm with error at most \(1/3\) on every formula.
\end{theorem}

Thus, assuming the stated SAT algorithm does not exist, the power \(1/2\)
is optimal. This leaves open even a factor of \(\log\log n\) multiplying
\(\sqrt{\log n}\) in the exponent of the gain.

Our verifier extends the square tests of Khot and Ponnuswami~\cite{kp}
to arrays of arbitrarily large fixed dimension. The coordinate lines
through one cell determine an entire accepting array. The difficulty is
to show that a dishonest proof cannot exploit the reuse of random masks.
We turn a table that passes too often into two successful players in
a repeated game. The players guess a short list of sparse points
at which a weighted sum of polynomial gradients makes their answers
agree. This decoding works even when the exponent in the inverse
theorem grows subpolynomially with the dimension. Sampling the graph
and counting proofs keeps its size small despite the many random bits.

The formal proof is in \emph{ArrayPCP-Hardness}~\cite{lean}. This paper explains
its statements and the arguments connecting them. Section~\ref{sec:check}
gives the verification record and describes the scope of the checks.

\newpage
\paragraph{Why the upper bound also covers coloring.}
For sufficiently large \(n\), set \(t=\floor{\sqrt{\log n}/24}\) and
\(m=2^{144t^2}\). Then \(t=\sqrt{\log m}/12\) and \(m\le n^{1/4}\).
While at least \(m\) vertices remain, run Song's algorithm~\cite[Theorem~4.6]{song}
on any \(m\) of them for at most \(m^{O(t)}\) steps. If it returns an
independent set of size at least \(2^t\), give the set a new color and
remove it. On failure or timeout, or when fewer than \(m\) vertices
remain, give each remaining vertex its own color.

If \(\chi(G)\le 2^t\), each chosen subgraph has an independent set of
size at least \(m/2^t\). Every call therefore succeeds, and we use at
most \(n/2^t+m\) colors. If \(\chi(G)>2^t\), even \(n\) colors give ratio
at most \(n/2^t\). Thus at most \(n\) calls give ratio
\(n/2^{\Omega(\sqrt{\log n})}\) in time \(n^{O(\sqrt{\log n})}\).
This comparison is separate from the Lean proof.

\section{Exactly what is proved}\label{sec:model}
Let \(G\) be a simple graph with vertices numbered from \(0\) to \(n-1\).
On every run, even an unsuccessful one, the solver returns a signed
binary integer \(z\). Success means
\begin{align*}
    \OPT(G)/R(n) &\le z\le\OPT(G)
       &&\text{for }\OPT=\alpha\text{ or }\omega,\\
    \chi(G)&\le z\le R(n)\chi(G)
       &&\text{for coloring.}
\end{align*}
Here \(\alpha,\omega,\chi\) are the independence number, clique number and
chromatic number. Only the value is required. The solver need not
exhibit an independent set, clique or coloring.

\paragraph{Machines and inputs.}
For fixed natural numbers \(c,b\) write
\[
                 Q_{c,b}(m)=2^{c\ceil{\log(m+2)}^b}.
\]
Each algorithm is a single probabilistic multitape Turing machine with
fair coins. Its time bound holds on every coin tape. The graph solver has
fixed constants \(q,c,b\) and time bound \(Q_{c,b}(n)\) for \(n\ge q\).
To frame a word, prefix each bit by \(1\) and append a final \(0\).
The solver receives only the \(n\) framed rows of the adjacency matrix,
a total of \(n(2n+1)\) bits. It receives no threshold or advice.
There are no requirements on malformed inputs or graphs below the cutoff.

The SAT machine has its own constants and clock \(Q_{c',b'}(N)\) for
the bit length \(N\) of the formula. A formula is a list of clauses,
each a list of signed binary variable names. Frame each name, append its sign
(the satisfying bit), frame the resulting literal, then frame the
concatenated literals of each clause. Concatenate these clauses.
The empty conjunction is true and an empty clause is false. On every
coin tape the machine halts and outputs a single bit. The probability
of output \(1\) is at least \(2/3\) for a satisfiable formula and at
most \(1/3\) otherwise.

\paragraph{Relation to search algorithms.}
Given an explicit solution, check feasibility and count the vertices
or distinct colors. Return zero for a malformed or infeasible answer.
This preserves every successful run. A machine running in time \(T(n)\)
writes at most \(T(n)\) bits, so the extra work is polynomial in \(n\)
and \(T(n)\) and hence quasipolynomial if \(T(n)\) is. This observation
and the extension from SAT to NP by polynomial reductions are outside
the formal theorem.

\pointer{\src{PalomarChallenge.lean}{PalomarChallenge} defines the encodings,
the machines and the success conditions.}

\newpage
\section{How proof checking became a graph problem}\label{sec:history}
Fix a verifier's random string. Each accepting list of answers is a
possible local view of a proof. Make these views the vertices of a
graph and join two if they disagree on a shared proof position. A proof
selects an independent set, and the views in any independent set can
be combined into a single proof. This is the conflict-graph form of
the construction of Feige, Goldwasser, Lov\'asz, Safra and
Szegedy~\cite{fglss}. Complementation exchanges independent set and
clique. Together with the PCP theorem of Arora and Safra~\cite{as}
and Arora, Lund, Motwani, Sudan and Szegedy~\cite{almss}, this connection
gave hardness of approximation within \(n^c\) for some \(c>0\).

\paragraph{How many answers are free?}
Suppose there are \(R\) random strings, each with \(F\) accepting views.
The graph has \(RF\) vertices. A perfect proof gives \(R\) independent
vertices. If every proof passes at most a fraction \(\delta\) of the
tests, the independence number is at most \(\delta R\). We would like
a large gap \(1/\delta\) without paying too much for \(F\).
This is the point of amortized free bits, developed by Bellare and
Sudan~\cite{bs} and Bellare, Goldreich and Sudan~\cite{bgs}. In this
example the cost is \(\log F/\log(1/\delta)\). H{\aa}stad~\cite{clique}
made this cost arbitrarily small, obtaining \(n^{1-\varepsilon}\)
hardness for clique under \(\mathrm{NP}\ne\mathrm{ZPP}\).

\paragraph{Why coloring needs more.}
Lund and Yannakakis~\cite{ly} obtained a polynomial hardness factor
for chromatic number. The obstacle to matching the clique bound is
visible in the same graph. In the soundness case, small independent
sets force many colors. In the completeness case, one perfect proof
may cover only a \(1/F\) fraction of the vertices. What covers the rest?
Feige and Kilian~\cite{fk} used randomized proofs to reach
\(n^{1-\varepsilon}\) hardness for coloring. Zuckerman~\cite{zuck}
derandomized the reductions for both problems, obtaining NP-hardness.
Our covering distribution in Section~\ref{sec:graph} gives each accepting
view a guaranteed chance of being covered.

\paragraph{Beyond a fixed power of \(n\).}
In the notation of Section~1, the preceding factor allows gain
\(n^\varepsilon\) for every fixed \(\varepsilon>0\).
Under stronger complexity assumptions, Khot~\cite{khot} reached
gain \(2^{(\log n)^{1-c}}\) for a constant \(c>0\), and Khot and
Ponnuswami~\cite{kp,pon} reached power \(3/4+\varepsilon\).
The square of tests in these constructions suggests a question. Can we increase
the number of entries tested much faster than the number of answers
one may choose freely? Our array does this. We must also control
the number of proofs and show that correlated answers to many
questions cannot defeat the test. These are the roles of sampling
and parallel repetition, respectively. Raz's theorem~\cite{raz}
underlies both the classical clique result~\cite{clique} and our
soundness argument. Section~\ref{sec:decode} explains which quantitative
form we need.

\newpage
\section{The graph gap and the square root}\label{sec:gap}
Here is a way to see the exponent before examining any verifier. Suppose
a reduction generates graphs of a fixed order \(n\) and an integer \(T\).
For satisfiable formulas every graph can be colored with \(a\) colors.
For unsatisfiable formulas, with high probability every independent set
has size less than \(T\). The reduction works as soon as
\begin{equation}\label{eq:gap}
                              aT<g(n).
\end{equation}
Indeed, a color class in the first case has size at least \(n/a\), so
a successful independent set solver reports at least \(g(n)/a>T\).
In the second case it reports less than \(T\) on a good graph.
For clique supply the complement. For coloring the first case gives
\(z\le an/g(n)<n/T\). In the second case each color covers fewer than
\(T\) vertices, so \(z>n/T\). The machine only has to compare integers.

\subsection{Two different costs}
The square verifier used by Khot and Ponnuswami~\cite{kp} performs
\(k^2\) linear tests with only \(2k\) free bits. Its design builds on
the low amortized query complexity verifiers of Sudan and
Trevisan~\cite{st98} and Samorodnitsky and Trevisan~\cite{st00},
as described by Khot~\cite[Section~10.3]{khotthesis} and
Ponnuswami~\cite[pp.~58--60]{pon}.

Fix an array dimension \(d\ge3\) and a prime \(p\ge d\). We test
\(k^d\) entries over \(\F\), yet an accepting array is determined by
only \(h=1+d(k-1)\) freely chosen field elements. These are the values
along the coordinate lines through one cell. The main difficulty is to
prove soundness for this higher-dimensional test. Section~\ref{sec:sound}
connects it to the \(U^d\) norm.
With \(D\) copies, the sampled graph of Section~\ref{sec:graph} satisfies
\begin{equation}\label{eq:costs}
     n=p^{D(k^d-1)},\qquad \log(aT)=O_{p,d}(Dk).
\end{equation}
The color bound \(a\) pays for the free answers. The threshold \(T\)
pays for the number of proofs that could explain an independent set.

\subsection{Choosing the dimension}
How many copies do we need? For \(L=\ceil{\log(N+2)}\), let \(k=L^B\).
One query uses \(u=k^dL^{14}\) equations. Section~\ref{sec:array} bounds
the length of one proof by \(2^{uL^2}\) bits. Section~\ref{sec:graph}
sets \(T\) just above the bit budget for all \(D\) proofs. To keep
\(\log T\) on the same scale as \(\log a\), we choose \(Dk=uL^2\), giving
\[
                  D=k^{d-1}L^{16}.
\]
In particular \(\log n\ge k^{2d-1}\) for all sufficiently large \(L\),
whereas \(Dk=k^dL^{16}\). The ratio of the powers of \(k\) is
\[
                 \frac{d}{2d-1}=\frac12+\frac{1}{4d-2}.
\]
Increasing \(d\) gives \(3/5,4/7,5/9,\ldots\). Choose \(d\) first so
that \(\eta=1/2+\gamma-d/(2d-1)>0\), then \(B\) so that
\(B(2d-1)\eta>16\). Now
\[
 \frac{\log(aT)}{(\log n)^{1/2+\gamma}}
     =O_{p,d}\bigl(L^{16-B(2d-1)\eta}\bigr)=o(1).
\]
This proves the strict inequality~\eqref{eq:gap} eventually.
Both \(d\) and \(B\) are constants of the machine. The graph order
remains quasipolynomial in \(N\).

\pointer{\modu{GraphScale}, \modu{GraphExponent} and \modu{FromSAT}
give the parameter choices. \modu{Decision} proves the threshold tests.}

\newpage
\section{From a verifier to a sampled graph}\label{sec:graph}
A proof is a table of field elements. For each seed the verifier reads
\(k^d\) distinct positions. An \emph{accepting view} assigns values to
these positions that make the verifier accept. Write
\[
       F=p^h,\qquad Q=p^{k^d-h-1},\qquad \Lambda=2^{Dk}.
\]
The next sections establish three properties.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item Each seed has \(F\) accepting views. There are at most \(2^\Lambda\) tables.
\item If the formula is satisfiable, a single distribution on tables covers
each accepting view of each seed with probability at least \(1/(2F)\).
A table covers a view if it agrees with all its answers.
\item Otherwise every fixed table passes a uniform seed with probability
at most \(1/Q\).
\end{itemize}

\paragraph{Sampling.}
A batch consists of \(D\) independent seeds, one for each of \(D\) tables.
A tuple of tables passes a batch if all \(D\) tests accept. In the
unsatisfiable case a fixed tuple passes with probability at most \(Q^{-D}\).
We draw \(M=Q^D\) independent batches so that each fixed tuple passes
at most one batch in expectation.

For each batch make a vertex for every choice of one accepting view per
seed. Join vertices that disagree at a common position of the same table.
This sampled FGLSS graph~\cite{fglss} has \(MF^D=p^{D(k^d-1)}\) vertices.
For every sample,
\[
 \alpha(G)=\max_{\text{tuples of tables}}\ \#\{\text{batches the tuple passes}\}.
\]
Indeed, a tuple selects one vertex in each batch it passes, and these
vertices are independent. Conversely, an independent set uses at most
one vertex per batch, since distinct choices in a batch conflict. Its
views agree wherever they overlap, so we can fill in the unused positions
arbitrarily to obtain a single tuple passing all those batches.

\paragraph{Coloring every sample.}
In the satisfiable case draw the \(D\) tables independently from the
covering distribution. The resulting independent set contains each
vertex with probability at least \(1/K\), where \(K=(2F)^D\). Giving
each independent set \(K\) times its probability as weight yields a
fractional coloring of weight \(K\).
Draw \(a=K(pDk^d+1)\) such sets independently.
The expected number of uncovered vertices is at most
\(n\exp(-a/K)<1\). Fix a cover and color each vertex by the first
set containing it.

\paragraph{Ruling out large independent sets.}
In the unsatisfiable case there are at most \(2^{D\Lambda}\) tuples.
Each passes any \(T\) specified batches with probability at most \(M^{-T}\).
Taking a union bound over tuples and choices of batches, for \(T=D\Lambda+11\),
\[
  \Pr[\alpha(G)\ge T]\le 2^{D\Lambda}\binom MT M^{-T}
           \le 2^{D\Lambda}/T!\le 2^{-22}.
\]
Indeed, \(T!\ge4^T\) for \(T\ge11\), by induction. Taking logarithms of
\(a\) and \(T\) gives~\eqref{eq:costs}.

Counting proofs instead of verifier random bits~\cite[Lemma~4.3.5]{pon}
matters because many seeds can query the same short table. Bansal
et al.~\cite[arXiv version, Lemmas 12--13]{bclnn} also sample constraints
and take a union bound over proofs before forming a graph.

\pointer{\modu{Graph} gives the general argument. \modu{ArrayGraph} and
\modu{GraphReduction} instantiate it with the array verifier.}

\newpage
\section{How to query an array}\label{sec:array}
\subsection{One equation, three lines of queries}
The verifier wants to do two things. It should be able to ask about a
variable without saying which equation it came from. It should also be
able to add queries and predict how an honest answer will change.
The following encoding does both.

\paragraph{What the outer reduction supplies.}
We have a list \(E\) of affine equations over \(\F\) on a set \(V\) of
variables. If the formula is satisfiable, there is one distribution on
assignments under which each fixed equation fails with probability at
most \(1/(uL)\). Otherwise every assignment violates at least an \(L^{-4}\)
fraction of the list. Repetitions count with their multiplicities.

Starting from the encoded version of Dinur's PCP theorem~\cite{dinur},
we turn the constant-gap constraint graph into a two-player projection
game and apply a constant number of parallel repetitions~\cite{raz,holenstein}.
Following Khot's covering method~\cite{khot,pon}, we use a three-query
test in the style of H{\aa}stad~\cite{hastad}. Its tables are folded, so
a representative determines answers on constant translates. Tensoring
the tests and converting to ternary equations gives both guarantees
above, with \(|E|\le 2^{O(L\log L)}\) and \(|V|\le 3|E|\).

\paragraph{The three lines.}
For an assignment \(z\), write \(z_j=z(v_{e,j})\) for the values assigned to the three variables
of equation \(e\). Its form and the three query directions are
\[
 z_3=z_1+\lambda_e z_2+c_e,\quad \lambda_e\ne0,\qquad
 q_{e,1}=(1,0),\quad q_{e,2}=(0,1),\quad q_{e,3}=(1,\lambda_e).
\]
Put \(y_e=(z_1,z_2)\) and \((c_{e,1},c_{e,2},c_{e,3})=(0,0,c_e)\).
If \(e\) holds, each \(z_j=q_{e,j}\cdot y_e+c_{e,j}\).
We want the answer to a query \(Y\in\F^2\) to be \(Y\cdot y_e\).
The verifier sends a symbol and subtracts a correction it computes
itself. Here is the rule for one block of a query.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}
\hline
Block \(Y\) & Symbol & Honest contribution & Correction\\
\hline
\(0\) & \(\bot\) & \(0\) & \(0\)\\
\(wq_{e,j}\), \(w\ne0\) & \((v_{e,j},w)\) & \(wz(v_{e,j})\) & \(wc_{e,j}\)\\
Off all three lines & \((e,Y)\) & \(Y\cdot y_e\) & \(0\)\\
\hline
\end{tabular}
\end{center}
The three directions are pairwise nonparallel because \(\lambda_e\ne0\).
Thus the rule is unambiguous. On a line the corrected contribution is
\[
    wz(v_{e,j})-wc_{e,j}=w(q_{e,j}\cdot y_e)=Y\cdot y_e.
\]
Off the lines the symbol includes the equation itself, so the table can
compute this dot product directly.

For instance, over \(\mathbb F_5\), take \(z_3=z_1+z_2+1\) and \(y_e=(1,2)\).
The query \((2,2)\) gives the symbol \((v_{e,3},2)\). The honest
contribution is \(2\cdot4=3\) in the field. Subtracting \(2\) leaves
\(1=(2,2)\cdot(1,2)\).

Why bother with the three special lines? Suppose \(v_{e,3}\) also
occurs first in an equation \(e'\). Asking for \((2,0)\) there gives
the very same symbol, this time with zero correction. If the rest of
the word and the cell are unchanged, even a dishonest table must give
the same raw answer. The soundness proof in Section~\ref{sec:decode}
uses this fact to compare two lists of equations.

\pointer{\modu{FixedGap}, \modu{FoldTestRows}, \modu{TernaryGap}
and \modu{ActiveSymbols}.}

\newpage
\subsection{From one word to the whole array}
Draw \(a=(e_1,\ldots,e_u)\) uniformly from \(E^u\), with replacement.
A \emph{mask} \(Y\) consists of \(u\) blocks in \(\F^2\).
Applying the rule on the preceding page block by block gives a word
\(W_a(Y)\) and a sum of corrections \(C_a(Y)\). The honest table
\(H_z(W)\) sums the contributions using just the word. If \(z\)
satisfies all equations in \(a\), its corrected answer is linear in the mask:
\[
 H_z(W_a(Y))-C_a(Y)=\sum_{j=1}^u Y_j\cdot y_{e_j}
                  =:\ell_{a,z}(Y).
\]
An arbitrary table need not add contributions. It can use the entire
word and the address of the cell to choose a single field element.

\paragraph{The test.}
Write \([k]=\{1,\ldots,k\}\). Draw \(dk\) independent uniform masks
\(X_{r,b}\), one for each \(r\in[d]\) and \(b\in[k]\).
For every cell \(i\in[k]^d\) form the mask and corrected answer
\[
 Y(i)=\sum_{r=1}^d X_{r,i_r},\qquad
 A_i=\pi(i,W_a(Y(i)))-C_a(Y(i)).
\]
Accept if the array is \emph{additive}, meaning that
\[
 A_i=c+\sum_{r=1}^d f_r(i_r),\qquad f_r(1)=0.
\]
Indeed, for an honest table on a satisfied list,
\(\ell_{a,z}(Y(i))=\sum_r\ell_{a,z}(X_{r,i_r})\).
Each summand depends on just one coordinate. Move its value at \(1\)
into \(c\) to obtain the displayed form.

The base cell \((1,\ldots,1)\) gives \(c\). Changing just coordinate
\(r\) to \(b\) gives \(c+f_r(b)\). These \(h=1+d(k-1)\) entries
can be chosen freely and determine the rest. Adding back the fixed
corrections gives exactly \(F=p^h\) accepting raw views per seed.
The cell index keeps all addresses distinct even if words coincide.

\paragraph{How to cover every accepting view.}
Khot~\cite[pp.~216--217]{khotthesis} randomizes the free answers using
extra bits in a Hadamard encoding. Here the cell index lets us add a
uniform additive array \(S\) directly. Draw \(z\) from the covering
distribution and \(S\) independently. Set
\(\pi(i,W)=H_z(W)+S_i\) for \emph{every} word. This chooses the
entire proof before the seed is known.

Now fix any seed and any accepting view, with corrected array \(A^*\).
By a union bound over the \(u\) positions, even with repetitions, \(z\)
satisfies the whole list with probability at least \(1-1/L\).
For each such \(z\) the unshifted array \(A\) is additive. Exactly one
shift, \(S=A^*-A\), hits the target. Thus the probability of covering
this view is at least \((1-1/L)/F\ge 1/(2F)\) for \(L\ge2\).

\paragraph{Size.}
The alphabet has size at most \(1+(p-1)|V|+p^2|E|\le4p^2|E|\).
Storing one field element per cell and word therefore takes at most
\(k^d 2^{O(uL\log L)}\ceil{\log p}\le 2^{uL^2}=2^{Dk}\) bits in
total for sufficiently large \(L\).

\pointer{\modu{ActiveVerifier}, \modu{ActiveCover} and \modu{ActiveSize}.}

\newpage

\section{Why a dishonest table cannot pass often}\label{sec:sound}
Suppose the formula is unsatisfiable. Fix any table \(\pi\). If the
\(k^d\) corrected answers were independent uniform field elements,
exactly \(F\) of the \(p^{k^d}\) equally likely arrays would pass.
Section~\ref{sec:graph} allows a factor of \(p\) more, so our target is
\[
            \Pr[\text{accept}]\le 1/Q=p\cdot F/p^{k^d}.
\]
Yet the verifier uses only \(dk\) random masks to generate all \(k^d\)
queries. Could a table exploit the overlap? We show that if it could,
we could predict something about its answers at a \emph{single} cell.

\subsection{Isolating one cell}
Fix the list \(a\) of equations. Write
\(b_{i,a}(Y)=\pi(i,W_a(Y))-C_a(Y)\) for the corrected answer at cell
\(i\) on mask \(Y\). We want to bound the probability that the entire
array \(A_i=b_{i,a}(Y(i))\) equals a prescribed array \(B\).
Write \(\ep(t)=\exp(2\pi\mathrm{i}t/p)\). The average of \(\ep(tx)\)
over \(t\in\F\) is one if \(x=0\) and zero otherwise. Applying this
identity at each cell gives
\[
 {\bf1}_{A=B}=\E_s\,\ep\Bigl(-\sum_j s_j B_j\Bigr)
                         \prod_j\ep\bigl(s_j b_{j,a}(Y(j))\bigr),
\]
where \(s\) is a uniform array of frequencies. The zero array contributes
\(p^{-k^d}\). For any other \(s\), pick a cell \(i\) with \(t=s_i\ne0\).

\paragraph{What makes one cell special?}
For \(d=3\), take \(i=(1,1,1)\). Freeze every mask except
\(X=X_{1,1}\), \(Y=X_{2,1}\) and \(Z=X_{3,1}\).
The chosen cell sees their sum. Every other cell misses at least one.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\hline
Cell & \((1,1,1)\) & \((1,1,2)\) & \((1,2,1)\) & \((2,2,1)\)\\
Unfrozen masks used & \(X,Y,Z\) & \(X,Y\) & \(X,Z\) & \(Z\)\\
\hline
\end{tabular}
\end{center}
Assign each other cell to one mask it misses and multiply the factors
in each group. With \(f=\ep(t b_{i,a})\), the product average becomes
\[
 \E_{X,Y,Z} f(X+Y+Z)\,g_X(Y,Z)\,g_Y(X,Z)\,g_Z(X,Y).
\]
Average over \(X\) first. The factor \(g_X\) comes outside that average
and has modulus one. Cauchy--Schwarz over \(Y,Z\) bounds the squared
modulus by the average squared modulus of the inner average. Expanding
the square introduces a second copy of \(X\) and eliminates \(g_X\).
Repeat for \(Y\) and \(Z\). Only \(f\) remains, evaluated at the eight
sums obtained by choosing one of the two copies of each mask.

\paragraph{The resulting bound.}
In \(d\) dimensions this bounds the modulus of the product average by
the Gowers norm \(\|f\|_{U^d}\). Its \(2^d\)-th power is the cube average
\[
 \|f\|_{U^d}^{2^d}=\E_{x,h_1,\ldots,h_d}
 \Delta_{h_1}\cdots\Delta_{h_d}f(x),\qquad
 \Delta_h f(x)=f(x+h)\overline{f(x)}.
\]
Here \(x\) is the sum of the first copies and each \(h_r\) is the
difference between the two copies of mask \(r\). They are independent
and uniform.

\pointer{\modu{ActiveFourier}, \modu{ActiveArray}, \modu{ActiveBox} and
\modu{NormConvention}.}

\newpage
\subsection{From a successful table to a polynomial prediction}
For a fixed nonzero frequency array \(s\), we chose \(i\) and \(t\)
without looking at the equation list \(a\). Averaging over that list,
we can therefore bound every nonconstant term in absolute value by
\[
       \delta=\max_{i,\,t\ne0}\E_a\|\ep(t b_{i,a})\|_{U^d}.
\]
The Fourier expansion is an \emph{average} over frequencies. Hence
\(\Pr[A=B]\le p^{-k^d}+\delta\) for every \(B\). Summing over the
\(F\) accepting arrays gives
\[
             \Pr[\text{accept}]\le F\bigl(p^{-k^d}+\delta\bigr).
\]
If \(\delta<p^{-2k^d}\), the right side is at most
\(2Fp^{-k^d}\le1/Q\). Thus a table that passes too often gives us a
fixed cell \(i\) and a fixed nonzero frequency \(t\) attaining
\(\delta\ge p^{-2k^d}\). What can we infer about this cell?

\paragraph{Structure means predictability.}
At order two, \(\|f\|_{U^2}^4=\sum_\xi|\widehat f(\xi)|^4\) for
normalized Fourier coefficients. Since \(\sum_\xi|\widehat f(\xi)|^2
\le1\) when \(|f|\le1\), a large norm forces correlation with some
linear phase. At order three we look for a quadratic phase. In general
we need the following quantitative statement, proved in Lean and
discussed in Section~\ref{sec:inside}.

\begin{theorem}[Inverse bound]\label{thm:inverse}
For \(3\le d\le p\) with \(p\) prime there is a function \(w(m)\ge1\)
such that for every \(\epsilon>0\), eventually \(w(m)\le m^\epsilon\).
For every \(f:\F^m\to\mathbb C\) with \(|f|\le1\) there is a polynomial
\(P\) of total degree at most \(d-1\) with
\[
       \left|\E_x f(x)\ep(-P(x))\right|
               \ge \bigl(\|f\|_{U^d}/2\bigr)^{w(m)}.
\]
\end{theorem}

\paragraph{What the predictor knows.}
Apply the theorem to \(f_a=\ep(t b_{i,a})\) for each list \(a\).
A mask has \(u\) blocks of two coordinates each, so \(m=2u\).
Divide the resulting polynomial by \(t\) to obtain \(P_a\).
We measure the bias of the prediction error by
\[
 z_a=\E_Y\ep\bigl(t(b_{i,a}(Y)-P_a(Y))\bigr),\qquad
 |z_a|\ge \bigl(\|f_a\|_{U^d}/2\bigr)^{w(2u)}.
\]
A uniform prediction error would give zero. We seek a bias on average
over lists. We need no guarantee of exact agreement for any given list.

Choose \(|\omega_a|=1\) with \(\omega_a z_a=|z_a|\), so different
lists cannot cancel one another. Convexity gives
\[
 \left|\E_a\omega_a z_a\right|=\E_a|z_a|
 \ge (\delta/2)^{w(2u)}\ge p^{-k^d L^{o(1)}}.
\]
Indeed, \(2u\) is polynomial in \(L\) and \(w(2u)=L^{o(1)}\).
The cell and frequency are common to all lists. The polynomial and
rotation may depend on the equations, but are fixed before we choose
which variable of each equation to inspect. The verifier never computes
them. We next use them to construct two players who agree too often.

\pointer{\modu{ActiveSoundness}, \modu{OrderTwo}, \modu{ActiveInverse},
\modu{AfterPFR} and \modu{SoftReduction}.}

\newpage
\section{Decoding by comparing two samples}\label{sec:decode}
The predictor from Section~\ref{sec:sound} knows the equations. On the
special lines of Section~\ref{sec:array}, the table sees only variable names
and scalars. This difference suggests a game. Can a player who sees the
equation agree with one who sees only a variable name?

\subsection{From the table to the game}
Draw a uniform equation \(e\) from the list and independently a uniform
position \(j\in\{1,2,3\}\). The players cannot communicate.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\hline
Player & Receives & Returns\\
\hline
Equation & \(e\) & \(y\in\F^2\), specifying a satisfying triple\\
Variable & The name \(v_{e,j}\) & A value \(z\in\F\) for that variable\\
\hline
\end{tabular}
\end{center}
They win if \(z=q_{e,j}\cdot y+c_{e,j}\). The three variables of an
equation are distinct, so the two questions together determine which
position to check. The equation player alone does not know \(j\).

Fix the variable player's strategy. It specifies an assignment, which
violates at least an \(L^{-4}\) fraction of the equations. On each such
equation every satisfying triple disagrees with the assignment somewhere.
Thus the players lose with probability at least \(1/(3L^4)\).

Now draw \(m\) independent rounds and require agreement in all of them.
Each player sees its entire list of questions before answering, so we
cannot simply multiply the one-round bounds. Raz's parallel repetition
theorem~\cite{raz} gives exponential decay for a fixed game of value below
one. Here the gap shrinks with \(L\). Holenstein's bound~\cite{holenstein}
uses the cube of the gap and the logarithm of the answer alphabet size,
here \(p^2\cdot p=p^3\). For fixed \(p\) this gives
\begin{equation}\label{eq:rep}
           \Pr[\text{win all \(m\) rounds}]\le \exp(-\Omega_p(m/L^{12})).
\end{equation}

\paragraph{Where do the rounds come from?}
Return to the fixed cell and frequency from Section~\ref{sec:sound}.
Let \(\epsilon=(p^{-2k^d}/2)^{w(2u)}\) be the correlation guaranteed
there. For each of the \(u\) positions choose \(j\) independently and
uniformly. Complete
\(q_{e,j}\) to a basis \(q_{e,j},q'\) of \(\F^2\) and draw independent
uniform \(w,r\in\F\). The block \(wq_{e,j}+rq'\) is uniform for every
choice of \(e,j\). Thus we have changed nothing in the correlation.
Call the block \emph{active} if \(r=0\). Its symbol then depends only
on \(v_{e,j}\) and \(w\), even when \(w=0\) and the symbol is blank.

\paragraph{How many can we keep?}
Each block is active independently with probability \(1/p\).
If \(M\) counts the active blocks, a Chernoff bound gives
\[
 \Pr[M<u/(2p)]\le \exp(-u/(8p))<\epsilon/2
\]
for large \(L\), since \(u=k^dL^{14}\) and \(w(2u)=L^{o(1)}\).
The integrand has modulus one, so these exceptional draws account for
less than half the guaranteed correlation. By averaging we can fix all
the \(r\)'s and the inactive data, retaining correlation of magnitude at
least \(\epsilon/2\) and \(m\ge u/(2p)\) active blocks. Their equations
and positions still have exactly the law of the \(m\) rounds above.

\pointer{\modu{ComparisonGame}, \modu{Repetition}, \modu{OccurrenceLaw},
\modu{ActiveSampling} and \modu{ActiveTail}.}

\newpage
\subsection{Two predictions for the same table entry}
Write \(x=((e_i,j_i))_{i=1}^m\) for a draw of the rounds, \(a=(e_i)_i\)
for the equation list and \(V(x)=(v_{e_i,j_i})_i\) for the list of names.
For active scalars \(w\in\F^m\), let \(T_{V(x)}(w)\) be the table answer
with the fixed inactive corrections subtracted. If we change the equations
and positions while keeping the names and scalars, the \emph{entire word}
stays the same. Even a dishonest table must give the same answer.

\paragraph{Where the corrections go.}
Let \(P_a\) denote the polynomial from Section~\ref{sec:sound} with
the inactive blocks fixed. It depends on the active equations alone.
The corrected answer is \(T_{V(x)}(w)-\sum_i w_i c_{e_i,j_i}\).
Moving the sum to the predictor gives
\[
 R_x(w)=P_a\bigl((w_iq_{e_i,j_i})_i\bigr)+\sum_i w_i c_{e_i,j_i}.
\]
Thus \(R_x\) has degree at most \(d-1\). With the rotation \(\omega_a\)
from Section~\ref{sec:sound}, put
\[
 f_V(w)=\ep(tT_V(w)),\qquad
 g_x(w)=\omega_a\ep(-tR_x(w)).
\]
Our surviving correlation says \(|\E_{x,w} f_{V(x)}(w)g_x(w)|\ge\epsilon/2\).

\paragraph{Making the table disappear.}
For each fixed list of names, all the predictors try to match the same
function of \(w\). To compare two of them, first draw \(x\) as
above. Keep \(V=V(x)\) and draw \(x'\) uniformly among all draws giving
that same list \(V\). Use the \emph{same} scalars \(w\) for both.

The order of sampling matters. In a single round a name occurring ten
times is ten times as likely as a name occurring once. In general, if
\(N_V\) draws out of \(N\) give \(V\), we choose that list with
probability \(N_V/N\). Given the list, the two draws are independent
and uniform among those \(N_V\) possibilities.

Now \(f_V(w)\) is fixed once \(V,w\) are fixed and has modulus one.
Cauchy--Schwarz followed by expansion of the square gives
\[
\begin{aligned}
 \epsilon^2/4
 &\le \left|\E_{V,w} f_V(w)\E_{x\mid V}g_x(w)\right|^2
 \le \E_{V,w}\left|\E_{x\mid V}g_x(w)\right|^2\\
 &=\operatorname{Re}\E_{V,x,x'}\E_w\overline{g_x(w)}g_{x'}(w)\\
 &\le \E_{V,x,x'}\left|\E_w\ep\bigl(t(R_x-R_{x'})(w)\bigr)\right|.
\end{aligned}
\]
For fixed \(x,x'\) the rotations are constant in \(w\) and have
modulus one, so they disappear inside the absolute value. We have eliminated
the arbitrary table and are left with a difference of two polynomials.

\paragraph{How many pairs are useful?}
Set \(p^{-s}=\epsilon^2/8\), so \(s=k^d L^{o(1)}\) and \(s\ge1\).
The final average is at least \(2p^{-s}\) and each term is at most one.
Hence with probability at least \(p^{-s}\) the polynomial
\(t(R_x-R_{x'})\) has bias at least \(p^{-s}\). The next step turns
this bias into agreement on all \(m\) answers.

\pointer{\modu{ActiveWord}, \modu{PairEnergy}, \modu{Pair} and
\modu{ComparisonInputs}.}

\newpage
\section{Why the players need only a short guess}\label{sec:guess}
\subsection{A gradient gives all the answers at once}
Take a good pair \(x,x'\) from Section~\ref{sec:decode}. The polynomial
\(S=t(R_x-R_{x'})\) has degree at most \(e=d-1<p\) and
\(\operatorname{bias}(S)=|\E_w\ep(S(w))|\ge p^{-s}\).
How can a statement about values of a polynomial tell the players what
to answer? Differentiate the formula for \(R_x\). With
\(Y_x(w)=(w_iq_{e_i,j_i})_i\), the chain rule gives
\[
 \frac{\partial R_x}{\partial w_i}(w)
   =q_{e_i,j_i}\cdot\nabla_i P_a(Y_x(w))+c_{e_i,j_i},
\]
where \(\nabla_i\) denotes the two partial derivatives in block \(i\).
This is precisely the expression the referee checks. If
\(\nabla S(w)=0\), then \(\nabla R_x(w)=\nabla R_{x'}(w)\), since
\(t\ne0\). The equation player could use the block gradients on the
right and the variable player could use \(\nabla R_{x'}(w)\). They
would agree in all \(m\) rounds.

Two issues remain. A biased polynomial of higher degree need not have
a stationary point. For instance, over \(\mathbb F_5\), \(x^3+x\) vanishes
on three inputs, so its bias is positive, yet \(3x^2+1\) never vanishes.
Also, specifying a point and the positions \(j_i\) needed to use it
could cost as much as guessing all the answers.
The following lemma deals with both issues. All gradients are formal
polynomial derivatives over \(\F\).

\begin{lemma}[Sparse gradients]\label{lem:grad}
Let \(2\le e<p\), \(m\ge1\), \(s\ge1\), and let \(S\) on \(\F^m\) have
degree at most \(e\) and bias at least \(p^{-s}\). There are points \(w_r\)
and coefficients \(\lambda_r\in\F\) such that
\[
 \sum_r\lambda_r=1,\qquad \sum_r\lambda_r\nabla S(w_r)=0.
\]
For \(H=\log(2+m)\) one can use at most \(C_eH^{e^2-4}\) points with
\(\sum_r(1+|\supp w_r|)\le C_e sH^{e^2-4}\).
\end{lemma}

The constant \(C_e\) depends only on \(e\). Call such a list a \emph{certificate}.
The first identity ensures that combining the answers with these
coefficients preserves the constant \(c_{e_i,j_i}\). The second ensures
that the two weighted gradients agree. The bounds limit how much of
the certificate the players must guess.

\paragraph{For quadratics one point suffices.}
For independent uniform \(y,h\), the two inputs \(y+h,y-h\) are
independent and uniform since \(p>2\). Their values differ by
\(2\nabla S(y)\cdot h\). Averaging over \(h\) therefore gives
\[
 \operatorname{bias}(S)^2
 =\E_{y,h}\ep(2\nabla S(y)\cdot h)
 =\Pr_y[\nabla S(y)=0]\ge p^{-2s}.
\]
Choose a stationary point \(y\) of smallest support \(J\). Two stationary
points agreeing outside \(J\) must coincide. Otherwise their difference
is a nonzero direction supported on \(J\). The stationary set is affine,
so adding a suitable multiple of this direction to \(y\) cancels one
more coordinate without introducing any new one. Projection outside
\(J\) is therefore injective. Counting gives
\(p^{m-2s}\le p^{m-|J|}\), hence \(|J|\le2s\). Take \(y\) with weight one.

\pointer{\modu{StrategyChain}, \modu{QuadraticBias}, \modu{Quadratic}
and \modu{SparseGradient}.}

\newpage
\subsection{How to lower the degree}
Here is an overview of the induction for \(e\ge3\). We seek a polynomial
\(P\) of degree at most \(e-1\) on the same space with two properties.
It must retain enough bias to apply induction. Also, at each point \(y\)
we must be able to express \(\nabla P(y)\) as a short affine combination
of gradients of \(S\) at points with few extra nonzero coordinates.

\paragraph{Find room to change one argument.}
Write \(S(x)=S_{<e}(x)+B(x,\ldots,x)\), with \(B\) symmetric and
\(e\)-linear. Taking \(e-1\) differences leaves an affine function.
Its linear part is \(e!\,B(v_1,\ldots,v_{e-1},\cdot)\).
Repeated Cauchy--Schwarz and averaging the resulting character give
\[
 \Pr_{v_1,\ldots,v_{e-1}}[B(v_1,\ldots,v_{e-1},\cdot)=0]
 \ \ge\ \operatorname{bias}(S)^{2^{e-1}} .
\]
We adapt the walk of Moshkovitz and Zhu~\cite[Sections~5--6]{mz}
on this zero set. Fix all arguments except one. Keeping the tuple in
the zero set now imposes linear equations on the remaining vector.
Choose pivot columns. After changing the free coordinates we can solve
for the pivot coordinates, provided the chosen pivots still work.

\paragraph{Control the corrections.}
The formal proof uses an extension field of degree \(\ell=O_e(H)\).
It transfers the zero count and finds a starting tuple and pivots
that work for two successive passes through the arguments. The first
pass gives a sparse starting zero. In the second, a formal parameter
records a perturbation in direction \(x\). Only the pivot coordinates
need corrections to this prescribed motion. The number of pivots per
argument is at most \(\rho=O_e(sH^{e-2})\).

\paragraph{Keep the bias.}
Fixing the correction coefficients gives a lower-degree expression for
the diagonal on the inputs that produce those corrections. To see the
degree drop, subtract the corrected multilinear expression from the
uncorrected one. The term using \(x\) in every argument cancels.
The inputs split according to their correction lists. Expanding the
tests for a list in additive characters and averaging selects one list
and one choice of multipliers. A linear projection back to \(\F\)
gives a polynomial \(P\) over the original field with
\[
 \deg P\le e-1,\qquad
 \operatorname{bias}(P)\ge p^{-s'},\qquad
 s'=s+\ell(e-1)^2\rho=O_e(sH^{e-1}).
\]

\paragraph{Lift the certificate.}
Each tensor term is a linear combination of evaluations of \(S\), by
the polarization identity
\[
 e!\,B(v_1,\ldots,v_e)=\sum_{A\subseteq[e]}(-1)^{e-|A|}
                    S\Bigl(\sum_{i\in A}v_i\Bigr).
\]
In the corrections, each \(v_i\) is either the input or a fixed sparse
vector. Differentiating gives the desired affine combination for
\(\nabla P(y)\). Each point lifts to \(O_e(H^e)\) points,
each with support at most \(|\supp y|+O_e(\rho)\). The number of points
in the inductive certificate is independent of \(s'\), so the extra
support costs only one factor of \(s\). The common logarithmic exponent
becomes \(((e-1)^2-4)+e+(e-1)=e^2-4\).

\pointer{\modu{PrimeZeros}, \modu{Sweeps}, \modu{Descent}, \modu{BiasDrop},
\modu{PrimeDescent}, \modu{Gradient} and \modu{SGCost}.}

\newpage
\subsection{What can the players actually know?}
Return to a good pair \(x,x'\). Its certificate may depend on both
draws. The equation player receives only the equations \(a\). The
variable player receives only the names \(V(x)\). We first describe
a common guess that would work for this pair, then fix a single guess
before the referee draws any questions.

\paragraph{Which positions must be guessed?}
For each certificate point \(w_r\), record its coefficient \(\lambda_r\)
and one triple
\[
                  (i,w_{r,i},j_i)\qquad\text{for each }w_{r,i}\ne0.
\]
For example, if \(w_r=(0,2,0,0,1)\), only the second and fifth positions
are needed. The other three blocks of \(Y_x(w_r)\) are zero whatever
the referee chose. This is where sparsity matters.

Given the guess and \(a\), the equation player can now form every
\(Y_x(w_r)\) and answer round \(i\) with
\[
       y_i=\sum_r\lambda_r\nabla_i P_a(Y_x(w_r)).
\]
Given the names, the variable player draws \(x'\) privately from their
conditional distribution as in Section~\ref{sec:decode}. It uses the
points and coefficients in the guess to return
\(b=\sum_r\lambda_r\nabla R_{x'}(w_r)\). With the correct guess,
\[
 b_i=\sum_r\lambda_r\frac{\partial R_x}{\partial w_i}(w_r)
    =q_{e_i,j_i}\cdot y_i+c_{e_i,j_i}.
\]
The first equality uses the vanishing weighted gradient of
\(t(R_x-R_{x'})\). The second uses the chain rule and
\(\sum_r\lambda_r=1\). Thus a single guess works in every round.

\paragraph{Fix the guess before play.}
There are at most \(p+3mp\le4pm\) choices for each item, counting
coefficients and triples. Lemma~\ref{lem:grad} bounds the length by
\(b_0=\floor{C_e sH^{e^2-4}}\). Thus the number of possible guesses is
\[
          G\le(4pm)^{b_0+1}=p^{O_{p,d}(sH^{e^2-3})}.
\]
Every good pair has at least one winning guess. Summing the winning
probabilities over all guesses therefore gives at least \(p^{-s}\).
Some fixed guess wins with probability at least \(p^{-s}/G\).
For each list of names the variable player can now fix a response at
least as successful as its conditional average. Both strategies are
deterministic and use only their respective questions.

\paragraph{The contradiction.}
Since \(m\le u\) is polynomially bounded in \(L\), we have
\(H=O(\log L)\). With \(s=k^d L^{o(1)}\), the players win with
probability at least \(p^{-k^d L^{o(1)}}\). But \(m\ge u/(2p)\) gives
\(m/L^{12}\ge k^dL^2/(2p)\). Thus~\eqref{eq:rep} gives a strictly
smaller upper bound for large \(L\). This proves soundness.

\pointer{\modu{Decoder}, \modu{StrategyGuess}, \modu{Strategy}, \modu{Guess},
\modu{LocalGame}, \modu{ComparisonCost} and \modu{Comparison}.}

\newpage
\section{Inside the inverse theorem}\label{sec:inside}
We adapt the affine fitting argument and scalar induction of the Hexagon
preprint~\cite[Proposition~6.1 and Section~6.2]{hex}, together with the
matrix stability arguments of its Appendices~A and~B. The dependence on
dimension allowed in Theorem~\ref{thm:inverse} lets us simplify the fitting
step by using sparse probes.
The dimension-independent claim in that preprint is neither assumed
nor certified by our proof.

\subsection{What should the derivatives have in common?}
Theorem~\ref{thm:inverse} asks for a single polynomial whose phase
correlates with \(f\). Induction will give us a different polynomial
for each of many derivatives of \(f\). How can we tell whether these
polynomials are pieces of one answer?

\paragraph{Try a cubic.}
On \(\F\) with \(p>3\), take \(Q(x)=x^3\) and \(f(x)=\ep(Q(x))\).
Then \(\Delta_h f=\ep(D_hQ)\), where \(D_hQ(x)=Q(x+h)-Q(x)\). Now
\[
 D_hQ(x)=3hx^2+3h^2x+h^3,\qquad D_vD_uD_hQ(0)=6huv .
\]
Even for this perfect example the coefficient of \(x\) depends
quadratically on \(h\). Asking for the entire row \(D_hQ\) to depend
linearly on \(h\) would fail. Taking two more differences discards the
offending terms and leaves a form linear in all three arguments.
Moreover, setting \(h=u=v=x\) and dividing by six gives back the cubic.
Any terms of degree at most two in the original polynomial would be
invisible to this calculation. We can look for them afterwards.

\paragraph{The rows supplied by induction.}
Work on \(V=\F^m\), with \(|f|\le1\). Ordinary Fourier analysis gives
the \(U^2\) case. For \(j\ge1\) and \(j+1<p\), suppose
\(\|f\|_{U^{j+2}}\ge\delta>0\). We have
\[
 \|f\|_{U^{j+2}}^{2^{j+2}}
       =\E_h\|\Delta_h f\|_{U^{j+1}}^{2^{j+1}} .
\]
Each summand is at most one. Thus for \(\theta=\delta^{2^{j+2}}/2\)
there is a set \(H\) of increments of density at least \(\theta\)
on which \(\|\Delta_h f\|_{U^{j+1}}\ge\theta\).
Induction gives polynomials \(P_h\) of degree at most \(j\) and a
common bound \(a>0\) with
\[
 \left|\E_x\Delta_h f(x)\ep(-P_h(x))\right|\ge a
 \qquad(h\in H).
\]
We choose each row separately. We keep only the symmetric
multilinear forms \(T_h(z)=D_{z_1}\cdots D_{z_j}P_h(0)\).
Our first goal is an affine rule in \(h\) for these forms. We must
allow some error, and we need a measure of error that still lets us
recover a polynomial at the end.

To see what an affine fit would buy us, imagine an exact fit
\(T_h(z)=A_0(z)+M(h,z)\), with \(M\) linear in \(h\). The offset
\(A_0\) disappears when taking differences between rows. If \(M\)
is also symmetric in all \(j+1\) arguments, its diagonal determines
the candidate leading term, just as in the cubic example. We will
have to handle both imperfect agreement and imperfect symmetry.

\pointer{\modu{NormConvention}, \modu{OrderTwo}, \modu{RowTransfer} and
\modu{Fitting}.}

\newpage
\subsection{Finding an affine rule one query at a time}
An affine rule preserves every parallelogram. For \(h_1+h_2=h_3+h_4\)
in \(H\), measure the failure of this test by the form
\(B=T_{h_1}+T_{h_2}-T_{h_3}-T_{h_4}\). Write \(z=(v,u)\), where
\(u\) lists the other \(j-1\) arguments. The key observation is
\[
 \operatorname{bias}(B)=\E_{u,v}\ep(B(v,u))
              =\Pr_u[B(\,\cdot\,,u)=0].
\]
Indeed, a nonzero linear functional of \(v\) is uniform on \(\F\),
so its phase averages to zero. Thus an appreciable bias gives
\emph{exact} equality of the two sums of queried functionals on an appreciable
fraction of queries \(u\).

\paragraph{Why do many tests pass?}
Take the full \(j\)-fold difference on each derivative row. The row
correlation gives a cube average at least \(a^{2^j}\). For fixed \(z\)
the factors involving \(f\) split into a function of \(x\) and a
function of \(x+h\). Cauchy--Schwarz in these two variables, followed
by averaging over \(z\), gives
\[
 \E_z\big\|1_H(h)\ep(-T_h(z))\big\|_{U^2(h)}^4
                  \ge (\theta a^{2^j})^4 .
\]
Expanding the fourth power counts ordered parallelograms in \(H\)
weighted by the bias above, normalized by \(|V|^3\). Consequently
many parallelograms have appreciable bias.

\paragraph{Turning tests into a prediction.}
For a fixed query the map \(h\mapsto T_h(\,\cdot\,,u)\) takes values
in the dual space \(V^*\). The graph form of polynomial Freiman--Ruzsa (PFR) says that
if a partial map between finite \(\F\)-spaces preserves at least
\(\rho |V|^3\) ordered parallelograms on its domain in \(V\), some
affine map agrees with it on at least \(\rho^{O_p(1)}|V|\) inputs
for \(0<\rho\le1/2\). We use the approximate homomorphism viewpoint
of Mili\'cevi\'c~\cite[Theorem~9]{mil}. Applying
Balog--Szemer\'edi--Gowers to the graph of the map gives a subset of
small doubling. The bounded torsion theorem of Gowers et al.~\cite{ggmt}
then leads to the affine agreement bound.

\paragraph{Why use sparse probes?}
Different queries may pass different tests. For each good parallelogram
we construct a linear correction that kills its defect for \emph{every}
query. The corrected forms retain biased agreement with the originals.
At a fixed query a short message describes the correction for all labels.
Grouping by message lets many parallelograms contribute to the same
fit. For \(j=1\) the query is empty and graph PFR alone suffices.

\paragraph{Why keep track of the first label?}
Think of a good parallelogram as an index for a correction and its
fitted rules. At each query, group indices by message and rule,
recording whether the rule predicts the corrected value at the first
label. For any three queries, most indices lie in large common groups
of successful predictions. Each first label accounts for at most
\(|V|^2\) parallelograms. A large group therefore supplies many
\emph{distinct} labels on which all three rules are correct for the
same correction. We next use this with the three queries in an
additivity test.

\pointer{\modu{FitEnergy}, \modu{Quadruples}, \modu{PFRAll},
\modu{SparseProbes}, \modu{TripleCells} and \modu{FiniteFit}.}

\newpage
\subsection{Making the rules consistent and integrating them}
For \(j\ge2\), write the fitted rule at query \(u\) as
\(h\mapsto C(u)(h,1)\). Thus \(C(u)\) is a matrix from
\(\F^{m+1}\) to \(V^*\). The extra column stores the affine offset.
The difficulty is that fitting each query separately gives no guarantee
of linearity in the \(j-1\) arguments of \(u\).

\paragraph{Why measure rank?}
Hold all query arguments except the \(i\)-th fixed. The discrepancy
between adding the answers and asking at the sum is the matrix
\[
 A=C(\ldots,x,\ldots)+C(\ldots,y,\ldots)-C(\ldots,x+y,\ldots).
\]
For every label \(h\) predicted correctly at all three queries,
\(A(h,1)=0\), since the corrected forms are multilinear. If there are
at least \(p^{-s}|V|\) such labels, the kernel contains at least a
\(p^{-s-1}\) fraction of the full input space. A matrix of rank \(r\)
has kernel fraction \(p^{-r}\), so \(r\le s+1\). This is how agreement
on labels bounds rank, even for a very large matrix.

\paragraph{Repair one argument at a time.}
Let \(r_i\) be the mean rank of \(A\) over the other arguments and
independent uniform \(x,y\). Zero means exact additivity, hence
linearity over the prime field. Simply replacing the whole table by
zero could lose all useful agreement. The matrix argument produces a
table \(D\) linear in slot \(i\), preserving every slot already linear,
with
\[
           \E_u\operatorname{rank}(C(u)-D(u))\le 2W(m)r_i .
\]
For fixed \(p,j\), \(W(m)\le m^\epsilon\) eventually for each
\(\epsilon>0\). The repair halves the defect repeatedly. The sum of
the ranks is an integer, so the process stops, and the movement costs
sum geometrically. 
\paragraph{Why does bounded movement help?}
A change of rank \(k\) has only
\(p^k\) possible outputs. Among the correctly predicted labels we can
keep a large class with identical change. Differences from an anchor
label in this class cancel the change. Averaging gives one anchor
that works on many queries. Transferring agreement back to the original
rows and symmetrizing in \(z\) gives a form \(M(h,z)\), multilinear and symmetric
in \(z\), and a fixed form \(A_0(z)\) with
\[
 \E_h 1_H(h)\operatorname{bias}\big(T_h-A_0-M(h,\cdot)\big)\ge b
\]
for a positive \(b\) within the loss allowed in Theorem~\ref{thm:inverse}.

\paragraph{Recover the polynomial.}
In the averaged cube test the inner average for fixed \(z\) is a
squared Fourier magnitude. The triangle inequality therefore lets us
drop the offset phase. Writing \(y=(h,z)\), the resulting test satisfies
\[
 \mu=\left|\E_{x,y}\Delta_{y_1}\cdots\Delta_{y_{j+1}}f(x)
              \ep(-M(y))\right|\ge(ab)^{2^j}.
\]
Comparing permutations controls the error of
symmetrizing also in \(h\). Since \(j+1<p\), the polynomial
\(Q(x)=M(x,\ldots,x)/(j+1)!\) has this symmetrized top difference.
We get \mbox{\(\|f\ep(-Q)\|_{U^{j+1}}\ge\mu^{1+2(j+1)!}\)}.
A second application of induction supplies the lower-degree polynomial
to add to \(Q\).

\pointer{\raggedright\modu{MatrixTest}, \modu{Anchor}, \modu{SideAssembly}, \modu{SlotContraction}, \modu{AffineTest},
\modu{Symmetrize} and \modu{ScalarInduction}. See also
\src{INVERSE.md}{INVERSE} and \src{SCOPE.md}{SCOPE}.}

\newpage
\section{One machine for every formula}\label{sec:machine}
There are two ways to get the wrong answer. On an unsatisfiable
formula we might draw a graph with a large independent set. Even on
a graph with the required gap, the solver might err. Running the
solver again on the same graph leaves the first risk untouched.
We therefore draw a \emph{fresh graph} for each vote.

\subsection{From one vote to a reliable answer}
\paragraph{First imagine ideal randomness.}
Draw a graph as in Section~\ref{sec:gap}. Keep the threshold \(T\)
and give the solver just the graph, complemented for clique. Use
independent solver coins. Let \(z\) be the magnitude of the signed
integer it returns. A successful answer is already nonnegative.
The rule on every run is
\[
 \text{vote yes if}\quad
 \begin{cases}
 z\ge T & \text{for independent set or clique},\\
 zT<n   & \text{for coloring}.
 \end{cases}
\]
On a satisfiable formula, every graph has the required coloring
before complementation. By~\eqref{eq:gap}, a successful solver gives
a yes vote, so the probability of yes is at least \(2/3\).
On an unsatisfiable formula, at most a \(2^{-22}\) fraction of graph
tapes are exceptional. On each remaining graph a yes vote requires a
solver error. Even counting every exceptional tape as a yes, the
probability of yes is at most \(1/3+2^{-22}<2/5\).
Thus a single vote is correct with probability at least \(3/5\)
in either case. We used the solver guarantee separately on every
graph of the promised order.

\paragraph{One rounding error per graph.}
Let \(r\) count the random tapes for the entire graph, including all
batches. Draw a uniform integer from \(0\) through \(2^\ell-1\) using
\(\ell=6+\ceil{\log r}\) fair bits, then take its residue modulo \(r\).
Each complete block of \(r\) consecutive integers gives the ideal
distribution. The final fragment has mass less than \(r/2^\ell\le1/64\).
Even if every vote there were wrong, the probability of a correct
vote would be at least
\[
             \frac{63}{64}\cdot\frac35>\frac7{12}.
\]
This accounts for all the rounding at once, however many random
choices go into a graph.

\paragraph{Why 128 votes suffice.}
Accept if at least 65 votes are yes. A tie rejects. Let \(X\) count
wrong votes. Either kind of error requires \(X\ge64\). Charge a
factor \(3/2\) for a wrong vote and \(1\) for a correct vote. The
mean factor is at most \(1+(5/12)/2=29/24\). Since each vote uses
fresh graph and solver bits, the expected product is at most
\((29/24)^{128}\). Markov's inequality gives
\[
 \Pr[X\ge64]\le\frac{\E[(3/2)^X]}{(3/2)^{64}}
 \le\frac{(29/24)^{128}}{(3/2)^{64}}
 =\left(\frac{841}{864}\right)^{64}<\frac13 .
\]

\pointer{\modu{Decision}, \modu{FairTape}, \modu{FairDecision}, \modu{Amplify},
\modu{SolveVote}, \modu{SolveLaw} and \modu{SolveCorrect}.}

\newpage
\subsection{Generating the graph and paying for the computation}
A distribution on graphs does not by itself give an algorithm.
We need a single machine that writes the graph explicitly and
satisfies the time bound even on its least favorable coin tape.
The inverse theorem enters only in the proof of the gap. The
generator never has to find a correlated polynomial.

\paragraph{What does the generator actually write?}
Starting from the formula, the generator constructs and numbers
the equations, keeping repeated occurrences separate. It interprets
the residue from the preceding page as a sequence of mixed-radix
digits. These give, in order, the choices of equations and field
elements for the copies in each batch. The tape can have an enormous
number \(r\) of possible values. Storing the residue takes only
\(O(1+\log r)\) bits. Division and remainder recover the individual
digits without enumerating the tapes.

A vertex number specifies a batch and the \(D\) additive codes.
Given two vertex numbers and the tape, we can reconstruct the
queried addresses and the raw answers required at them. We can
therefore test for a conflict without constructing a full proof
table. Doing this for every ordered pair writes the adjacency rows
in the encoding of Section~\ref{sec:model}. For clique we flip only
the off-diagonal entries. The generator also writes \(T\) in binary.
The caller keeps \(T\) for the comparison after the solver returns.

\paragraph{Where does uniformity enter?}
The machine computes \(n\) from the formula. It can afford to write
\(n\) in unary and use this string internally to run loops of length
polynomial in \(n\). This is why we can pay for writing an explicit
graph without being given its size as advice.
The formal generator theorem fixes the vertex and tape numberings
before the random bits are chosen. It proves that the output has the
distribution analyzed above and bounds the running time by a fixed
polynomial in the graph order \(n\).

\paragraph{Why do short formulas cause no exception?}
Let \(N_0\) be the generator's cutoff in bits and \(q\) the solver's
cutoff in vertices. Prepend \(N_0+q\) copies of \(x\lor\neg x\).
This preserves satisfiability and adds a fixed number of bits even
to the empty formula. The new length \(N'\) is at least \(N_0\)
and at least \(q\). With \(L'=\ceil{\log(N'+2)}\) the generator gives
\[
       q\le N'+2\le 2^{(L')^3}\le n
                    \le 2^{(L')^{B(2d-1)+17}} .
\]
The lower bound puts every graph within the solver's promise.
The upper bound makes \(\log n\) polynomially bounded in
\(\ceil{\log(N+2)}\) for the \emph{original} length \(N\).

\paragraph{One clock for the whole computation.}
Generating the graph costs polynomial time in \(n\) and solving it
costs quasipolynomial time in \(n\). The running time of each stage
bounds the length of the word it passes to the next, including the
solver's report on an unsuccessful run. Thus reading the report,
comparing integers and repeating the experiment 128 times all fit
within \(Q_{c',b'}(N)\) for fixed \(c',b'\). This bound applies to
the very program whose error we bounded above, proving
Theorem~\ref{thm:main}.

\pointer{\raggedright\src{Generator.lean}{Generator}, \modu{GenDigitTape},
\modu{GenSpec}, \modu{GenCharge}, \modu{SolvePad}, \modu{SolveRepeat}, \modu{SolveClock},
\modu{SolveRun} and \src{Hardness.lean}{Hardness}.}

\newpage
\begingroup
\renewcommand{\paragraph}[1]{\par\addvspace{1.6ex}\noindent\textbf{#1}\enspace\ignorespaces}
\section{Reading and checking the formal proof}\label{sec:check}
The Lean development gives the full proof. This overview links to a fixed revision.

\paragraph{What does the final theorem quantify over?}
\src{PalomarChallenge.lean}{PalomarChallenge.lean} imports only \mbox{Mathlib} modules.
A transition reads the state, scanned symbols and a fair bit.
The predicate \texttt{solves} requires halting with valid output on every
tape and counts correct tapes. Only the final theorem is left open.
\src{PalomarSolution.lean}{PalomarSolution.lean} proves \texttt{sat\_of\_solver}
and its contrapositive \texttt{conditional\_sat\_hardness} in
\texttt{ArrayHardness.Registry.Tapes}. \src{TapeBridge.lean}{TapeBridge}
proves step-by-step agreement with the library machines in
\src{Hardness.lean}{Hardness}.

\paragraph{Where do the mathematical assumptions enter?}
The only complexity assumption in the contrapositive is the
nonexistence of the SAT machine in Section~\ref{sec:model}.
The separate \src{Challenge.lean}{Challenge.lean} states the finite
graph reduction and Theorem~\ref{thm:inverse}. It leaves the graph
constructor and both proofs open. \src{Solution.lean}{Solution.lean}
defines the constructor and proves both results.
\src{Generator.lean}{Generator.lean} establishes the running time
for that same constructor. Neither challenge is imported by the proof.

We use CSLib's machine definitions, CSLib Frontier's PCP and parallel
repetition theorems, and the PFR and AddCombi libraries. The repetition
proof follows Holenstein's argument for Raz's theorem~\cite{raz,holenstein}.
\src{SOURCES.md}{SOURCES} lists sources, licenses and revisions.
\src{UNIFORMITY.md}{UNIFORMITY} traces the machine proof.

\paragraph{What was checked?}
The final proof uses only \texttt{propext}, \texttt{Quot.sound} and
\texttt{Classical.choice}. In the \src{VERIFICATION.md}{local Lean 4.37.0 checks},
\src{checks/ComparatorPalomar.json}{Comparator} matched the theorem to the
independent statement with all definitions fixed. The \texttt{con-ron}
kernel compared both exports. NanoDa checked the solution export.
The theorem also passed Palomar's mechanical checks~\cite{lean}.
The \src{checks/PalomarChecks.lean}{supplementary checks} include the
approximation inequalities and the two SAT acceptance bounds.

For the Lean checks, dependency inspection and kernel replay, follow
the setup in the \src{README.md}{README} and run \texttt{sh scripts/check.sh}.
The command \texttt{sh scripts/replay-palomar.sh} builds fresh exports
and runs \texttt{con-ron}. The README gives a separate Linux command
for Comparator. NanoDa was run separately.

Readers should check that the definitions capture the intended complexity statement.
Kernel checks alone cannot establish that correspondence or certify this exposition.

\paragraph{Provenance and use of AI.}
Magn\'us M. Halld\'orsson directed the research and takes responsibility
for the present work. In dialogue with the author, ChatGPT proposed
the array verifier and sparse-gradient argument in the research draft
of 19 December 2026~\cite{draft}. In a subsequent working manuscript,
Claude (Fable) replaced auxiliary random suffixes by cell-indexed
tables and a direct additive shift. Claude Opus explored further
simplifications.

Codex agents developed and adapted substantial parts of the mathematical
argument, wrote the project-specific Lean formalization, integrated
existing formal libraries and drafted this article. Separate agents
reviewed selected arguments and theorem statements. The author reviewed
the theorem statement and the mathematical exposition with AI
assistance. A full independent human review has not been completed.

\paragraph{Acknowledgments.}
I thank Nicolaos Matsakis for the initial prompt that led to a version
of the lower bound conditional on the inverse theorem claimed in the
Hexagon preprint~\cite{hex}. I thank him and Pavel Vesel\'y for helpful
discussions on independent set and coloring.

\newpage
\endgroup


\begin{thebibliography}{99}
\bibitem{almss}
Sanjeev Arora, Carsten Lund, Rajeev Motwani, Madhu Sudan and Mario Szegedy.
\href{https://doi.org/10.1145/278298.278306}{Proof verification and the hardness
of approximation problems}. \emph{Journal of the ACM} 45(3), 501--555, 1998.

\bibitem{as}
Sanjeev Arora and Shmuel Safra.
\href{https://doi.org/10.1145/273865.273901}{Probabilistic checking of proofs:
a new characterization of NP}. \emph{Journal of the ACM} 45(1), 70--122, 1998.

\bibitem{bclnn}
Nikhil Bansal, Parinya Chalermsook, Bundit Laekhanukit, Danupon Nanongkai
and Jesper Nederlof. \href{https://doi.org/10.1007/s00453-018-0512-8}{New tools
and connections for exponential-time approximation}. \emph{Algorithmica} 81(10), 3993--4009,
2019. \href{https://arxiv.org/abs/1708.03515v1}{arXiv:1708.03515v1}.

\bibitem{bgs}
Mihir Bellare, Oded Goldreich and Madhu Sudan.
\href{https://doi.org/10.1137/S0097539796302531}{Free bits, PCPs, and
nonapproximability---towards tight results}. \emph{SIAM Journal on Computing}
27(3), 804--915, 1998.

\bibitem{bs}
Mihir Bellare and Madhu Sudan.
\href{https://cseweb.ucsd.edu/~mihir/papers/inr.pdf}{Improved
non-approximability results}. \emph{STOC}, 184--193, 1994.

\bibitem{dinur}
Irit Dinur. The PCP theorem by gap amplification.
\emph{Journal of the ACM} 54(3), Article 12, 2007.

\bibitem{fk}
Uriel Feige and Joe Kilian.
\href{https://doi.org/10.1006/jcss.1998.1587}{Zero knowledge and the
chromatic number}. \emph{Journal of Computer and System Sciences}
57(2), 187--199, 1998.

\bibitem{fglss}
Uriel Feige, Shafi Goldwasser, L\'aszl\'o Lov\'asz, Shmuel Safra and
Mario Szegedy. Interactive proofs and the hardness of approximating
cliques. \emph{Journal of the ACM} 43(2), 268--292, 1996.

\bibitem{ggmt}
W.~T. Gowers, Ben Green, Freddie Manners and Terence Tao.
Marton's conjecture in abelian groups with bounded torsion.
\emph{Annales de la Facult\'e des Sciences de Toulouse. Math\'ematiques}
(6) 35(1), 1--33, 2026.
\href{https://doi.org/10.5802/afst.1839}{doi:10.5802/afst.1839}.

\bibitem{lean}
Magn\'us M. Halld\'orsson.
\emph{Conditional hardness of approximating independent set, clique and coloring}. Lean 4
formalization, 2026. \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/51388207550}{\mbox{Palomar verification}}.\\\href{\repo/tree/\rev}{GitHub revision
\texttt{\rev}}.

\bibitem{clique}
Johan H{\aa}stad.
\href{https://doi.org/10.1007/BF02392825}{Clique is hard to approximate
within \(n^{1-\varepsilon}\)}. \emph{Acta Mathematica} 182, 105--142, 1999.

\bibitem{hastad}
Johan H{\aa}stad. Some optimal inapproximability results.
\emph{Journal of the ACM} 48(4), 798--859, 2001.

\bibitem{holenstein}
Thomas Holenstein. Parallel repetition: simplifications and the no-signaling
case. \emph{Theory of Computing} 5, 141--172, 2009.
\href{https://arxiv.org/abs/cs/0607139}{arXiv:cs/0607139}.

\bibitem{khot}
Subhash Khot. Improved inapproximability results for MaxClique, chromatic
number and approximate graph coloring. \emph{FOCS}, 600--609, 2001.

\bibitem{khotthesis}
Subhash Khot. \emph{New Techniques for Probabilistically Checkable
Proofs and Inapproximability Results}. PhD thesis, Princeton University, 2003.

\bibitem{kp}
Subhash Khot and Ashok Kumar Ponnuswami.
Better inapproximability results for MaxClique, chromatic number and
Min-3Lin-Deletion. \emph{ICALP}, LNCS 4051, 226--237, 2006.
\href{https://doi.org/10.1007/11786986_21}{doi:10.1007/11786986\_21}.

\bibitem{lovett}
Shachar Lovett. Approximating independent sets using additive
combinatorics. 2026. \href{https://arxiv.org/abs/2610.25047v1}{arXiv:2610.25047v1}.

\bibitem{ly}
Carsten Lund and Mihalis Yannakakis.
\href{https://doi.org/10.1145/185675.306789}{On the hardness of approximating
minimization problems}. \emph{Journal of the ACM} 41(5), 960--981, 1994.

\bibitem{mil}
Luka Mili\'cevi\'c. A quasipolynomial inverse theorem for the
\(U^k(\mathbb F_p^n)\) norm in the high characteristic. 2026.
\href{https://arxiv.org/abs/2609.33733}{arXiv:2609.33733}.

\bibitem{mz}
Guy Moshkovitz and Daniel G. Zhu. Quasi-linear relation between partition
and analytic rank. 2022. \href{https://arxiv.org/abs/2211.05780}{arXiv:2211.05780}.

\bibitem{pon}
Ashok Kumar Ponnuswami. \emph{Intractability Results for Some Computational
Problems}. PhD thesis, Georgia Institute of Technology, 2008.

\bibitem{raz}
Ran Raz. \href{https://doi.org/10.1137/S0097539795280895}{A parallel
repetition theorem}. \emph{SIAM Journal on Computing} 27(3), 763--803, 1998.

\bibitem{st00}
Alex Samorodnitsky and Luca Trevisan.
\href{https://doi.org/10.1145/335305.335329}{A PCP characterization of NP
with optimal amortized query complexity}. \emph{STOC}, 191--199, 2000.

\bibitem{song}
Zhao Song. Improved quasi-polynomial-time approximation for maximum
independent set. 2026.
\href{https://arxiv.org/abs/2610.35228v1}{arXiv:2610.35228v1}.

\bibitem{st98}
Madhu Sudan and Luca Trevisan.
\href{https://doi.org/10.1109/SFCS.1998.743425}{Probabilistically checkable
proofs with low amortized query complexity}. \emph{FOCS}, 18--27, 1998.

\bibitem{zuck}
David Zuckerman.
\href{https://theoryofcomputing.org/articles/v003a006/}{Linear degree
extractors and the inapproximability of Max Clique and Chromatic Number}.
\emph{Theory of Computing} 3, 103--128, 2007.

\bibitem{hex}
Anonymous. \emph{Polynomial inverse theorems for the Gowers norms over
prime fields of high characteristic}. Primarily AI-generated preprint,
14 December 2026.
\href{https://hexagonmath.org/2612.01742v1}{Hexagon 2612.01742v1}.

\bibitem{draft}
\emph{The Approximation Exponent for Independent Set, Clique, and Coloring}.
Unpublished research draft, 19 December 2026.
\end{thebibliography}
\end{document}